\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Verified Okasaki Red-Black Trees in Lean~4: Color and Black-Height Invariants, Exact Logarithmic Height Bounds, Balancing, Insertion, and Sorting}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{RedBlackTrees.lean}, namespace \texttt{RedBlackTrees}, 1{,}320 lines, 51{,}449 bytes) of Okasaki's purely functional Red-Black trees over an arbitrary decidable total strict linear order. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~the Red-Black color invariant (no red-red parent-child edge), relaxed root-violation invariant, black-root condition, and inductive uniform black-height relation, proving uniqueness and equality with the leftmost-path black-height function; (ii)~exact structural size and logarithmic height bounds, including $2^{\mathrm{bh}(t)} - 1 \le \mathrm{size}(t)$, $\mathrm{bh}(t) \le h(t) \le 2\,\mathrm{bh}(t)$ for black-rooted trees, $h(t) \le 2\,\mathrm{bh}(t) + 1$ without the black-root assumption, $2^{\lfloor h(t)/2 \rfloor} \le \mathrm{size}(t) + 1$, the general binary-tree upper bound $\mathrm{size}(t) + 1 \le 2^{h(t)}$, and explicit \texttt{Nat.log2} bounds $\lfloor \log_2(\mathrm{size}(t) + 1) \rfloor \le h(t) \le 2\lfloor \log_2(\mathrm{size}(t) + 1) \rfloor$; (iii)~binary search lookup (\texttt{contains}) with exact membership equivalence on BSTs and comparison-count bound $\mathrm{containsSteps}(k, t) \le h(t) \le 2\lfloor \log_2(\mathrm{size}(t) + 1) \rfloor$; (iv)~Okasaki's 4-case \texttt{balance} function, proving exact preservation of membership, size, black-height, and strict BST ordering, together with restoration of the no-red-red invariant from a single root violation; (v)~verified insertion (\texttt{ins}, \texttt{makeBlack}, and \texttt{insert}) preserving strict BST ordering, black-height (unchanged or incremented by~1), the color invariant, the black-root condition, exact membership equivalence $\mathrm{mem}(k, \mathrm{insert}(x, t)) \leftrightarrow k = x \lor \mathrm{mem}(k, t)$, and exact size updates; (vi)~verified \texttt{fromList} construction and in-order traversal sorting (\texttt{rbSort}) yielding strictly sorted, duplicate-free lists; and (vii)~concrete \texttt{Nat} non-vacuity and bound-sharpness witnesses. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, and only standard Lean axioms (25 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 2 using \texttt{propext} and \texttt{Classical.choice}; and 3 using \texttt{propext}).
\end{abstract}


\section{Introduction}
Red-Black trees, introduced by Bayer \cite{bayer1972} and refined by Guibas and Sedgewick \cite{guibas1978}, are among the most widely deployed self-balancing binary search trees. In a seminal functional-programming pearl, Okasaki \cite{okasaki1999} replaced the imperative parent-pointer rotations and case analyses of classic implementations with a remarkably concise, purely functional 4-case \texttt{balance} function that resolves any single red-red violation directly beneath a black parent node.

This manuscript documents a single-file, zero-import Lean~4.37.1 formalization (\texttt{RedBlackTrees.lean}, namespace \texttt{RedBlackTrees}) of Okasaki's Red-Black trees. Every definition, structural bound, rotation invariant, lookup correctness proof, insertion proof, list-construction proof, and sorting proof is kernel-checked by Lean~4.37.1 \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are archived in \texttt{anc/verification.log}.

\section{Order Interface, Tree Representation, and Invariants}
\label{sec:model}

To remain fully polymorphic and zero-import, keys range over any type $\alpha : \mathrm{Type}\,u$ equipped with a decidable total strict linear order (\texttt{RBOrd}):
\[
\mathrm{lt} : \alpha \to \alpha \to \mathrm{Prop}, \qquad
\mathrm{lt\_irrefl},\; \mathrm{lt\_trans},\; \mathrm{lt\_trichotomous},
\]
together with decidable equality and strict-order decision procedures marked \texttt{instance\_reducible}. We derive asymmetry (\texttt{RBOrd.lt\_asymm}) and inequality from strict comparison (\texttt{RBOrd.ne\_of\_lt}, \texttt{RBOrd.ne\_of\_gt}), and provide concrete instances \texttt{instRBOrdNat} and \texttt{instRBOrdInt}.

\begin{definition}[Colored Binary Trees and Metrics]
A \emph{color} is an element of $\mathrm{Color} = \{\mathtt{R}, \mathtt{B}\}$. A \emph{Red-Black tree} (\texttt{RBTree}\,$\alpha$) is generated by $\mathtt{empty}$ and $\mathtt{node}\,c\,l\,x\,r$ for $c \in \mathrm{Color}$, $l, r : \mathrm{RBTree}\,\alpha$, and $x : \alpha$. Its structural metrics are:
\begin{align*}
\mathrm{size}(\mathtt{empty}) &= 0, & \mathrm{size}(\mathtt{node}\_ \,l\,\_\,r) &= \mathrm{size}(l) + 1 + \mathrm{size}(r), \\
h(\mathtt{empty}) &= 0, & h(\mathtt{node}\_\,l\,\_\,r) &= \max(h(l), h(r)) + 1, \\
\mathrm{bh}(\mathtt{empty}) &= 0, & \mathrm{bh}(\mathtt{node}\,\mathtt{R}\,l\,\_\,\_) &= \mathrm{bh}(l), \\
& & \mathrm{bh}(\mathtt{node}\,\mathtt{B}\,l\,\_\,\_) &= \mathrm{bh}(l) + 1.
\end{align*}
The root-recoloring function \texttt{makeBlack} maps \texttt{empty} to \texttt{empty} and $\mathtt{node}\_\,l\,x\,r$ to $\mathtt{node}\,\mathtt{B}\,l\,x\,r$.
\end{definition}

Note that $\mathrm{makeBlack}$ preserves \texttt{size}, \texttt{height}, membership, and strict BST ordering (\texttt{makeBlack\_size}, \texttt{makeBlack\_height}, \texttt{makeBlack\_mem}, \texttt{makeBlack\_isBST}), and always yields a black-rooted tree (\texttt{isBlackRoot\_makeBlack}).

\begin{definition}[Membership, BST Ordering, and Red-Black Invariants]
Membership $\mathrm{mem}(k, t)$ holds for $t = \mathtt{node}\_\,l\,x\,r$ iff $\mathrm{mem}(k, l) \lor k = x \lor \mathrm{mem}(k, r)$ (and is false for \texttt{empty}).
\begin{itemize}
\item \emph{Strict BST ordering} (\texttt{IsBST t}): at every node $\mathtt{node}\_\,l\,x\,r$, every $y$ with $\mathrm{mem}(y, l)$ satisfies $y < x$, every $y$ with $\mathrm{mem}(y, r)$ satisfies $x < y$, and both subtrees satisfy \texttt{IsBST}.
\item \emph{Black root} (\texttt{isBlackRoot t}): true on \texttt{empty} and black-rooted nodes; false on red-rooted nodes. (A Boolean mirror \texttt{isBlackRootBool} supports exact case-splitting on root recoloring.)
\item \emph{Color invariant} (\texttt{NoRedRed t}): no red node has a red child anywhere in $t$.
\item \emph{Relaxed color invariant} (\texttt{AlmostNoRedRed t}): true on \texttt{empty}; on $\mathtt{node}\_\,l\,x\,r$, both $l$ and $r$ satisfy \texttt{NoRedRed} (so a red-red edge can appear only at the root).
\item \emph{Uniform black-height} (\texttt{HasBlackHeight t n}): defined inductively with \texttt{empty} at height~$0$, red nodes preserving height~$n$ from both children, and black nodes incrementing height~$n$ from both children to $n + 1$.
\end{itemize}
A tree satisfies \texttt{IsRBTree t} if it has \texttt{isBlackRoot t}, \texttt{NoRedRed t}, and $\exists n,\; \mathrm{HasBlackHeight}\,t\,n$. It satisfies \texttt{IsOrderedRBTree t} if both \texttt{IsRBTree t} and \texttt{IsBST t} hold.
\end{definition}

By structural induction on the derivation, any uniform black-height witness agrees with the leftmost-path computation (\texttt{HasBlackHeight.eq\_blackHeight}) and is therefore unique (\texttt{HasBlackHeight.unique}). Moreover, \texttt{makeBlack} upgrades \texttt{AlmostNoRedRed t} to \texttt{NoRedRed (makeBlack t)} (\texttt{makeBlack\_noRedRed}) and either preserves the exact black-height (if the root is already black or empty) or increments it by~$1$ (if the root is red), as captured in \texttt{makeBlack\_hasBlackHeight} and \texttt{makeBlack\_hasBlackHeight\_exact}.

\section{Exact Size, Black-Height, and Logarithmic Height Bounds}
\label{sec:bounds}

All core quantitative properties of Red-Black trees are proved purely from \texttt{NoRedRed}, \texttt{HasBlackHeight}, and \texttt{isBlackRoot}, without requiring any ordering assumptions.

\begin{theorem}[Black-Height Lower Bound on Size]
If \texttt{HasBlackHeight t n}, then
\[
2^n \le \mathrm{size}(t) + 1
\quad (\text{\normalfont\texttt{size\_add\_one\_ge\_pow\_of\_hasBlackHeight}}),
\]
and hence $2^n - 1 \le \mathrm{size}(t)$ (\texttt{size\_ge\_pow\_sub\_one\_of\_hasBlackHeight}). In particular, every \texttt{IsRBTree t} satisfies
\[
2^{\mathrm{bh}(t)} - 1 \le \mathrm{size}(t)
\quad (\text{\normalfont\texttt{rb\_size\_ge\_pow\_blackHeight}}).
\]
\end{theorem}
\begin{proof}
Induct on \texttt{HasBlackHeight t n}. For \texttt{empty}, $2^0 = 1 \le 0 + 1$. For a red node with both children at black-height~$n$, the inductive hypothesis on either child gives $2^n \le \mathrm{size}(l) + 1 \le \mathrm{size}(l) + 1 + \mathrm{size}(r) + 1$. For a black node with children at black-height~$n$, we have
\[
2^{n+1} = 2^n + 2^n \le (\mathrm{size}(l) + 1) + (\mathrm{size}(r) + 1) = \mathrm{size}(t) + 1. \qedhere
\]
\end{proof}

We also verify the trivial lower bound on height in terms of black-height: if \texttt{HasBlackHeight t n}, then $n \le h(t)$ (\texttt{blackHeight\_le\_height}), giving $\mathrm{bh}(t) \le h(t)$ for every \texttt{IsRBTree t} (\texttt{rb\_blackHeight\_le\_height}).

\begin{theorem}[Height Upper Bounds in Terms of Black-Height]
\label{thm:height-bh}
Let $t$ satisfy \texttt{NoRedRed t} and \texttt{HasBlackHeight t n}. Then (\texttt{height\_le\_two\_bh\_aux}):
\begin{enumerate}
\item if \texttt{isBlackRoot t}, then $h(t) \le 2n$ (\texttt{height\_le\_two\_bh\_of\_blackRoot});
\item unconditionally (even if the root is red), $h(t) \le 2n + 1$ (\texttt{height\_le\_two\_bh\_add\_one}).
\end{enumerate}
Consequently, every \texttt{IsRBTree t} satisfies $h(t) \le 2\,\mathrm{bh}(t)$ (\texttt{rb\_height\_le\_two\_bh}) and $h(t) \le 2\,\mathrm{bh}(t) + 1$ (\texttt{rb\_height\_le\_two\_bh\_add\_one}).
\end{theorem}
\begin{proof}
By induction on \texttt{HasBlackHeight t n}. For \texttt{empty}, $h = 0 \le 0 \le 1$. For a red node $\mathtt{node}\,\mathtt{R}\,l\,x\,r$ at black-height~$n$, \texttt{NoRedRed} forces both $l$ and $r$ to be black-rooted (or empty), so by the first part of the inductive hypothesis $h(l) \le 2n$ and $h(r) \le 2n$; hence $h(t) = \max(h(l), h(r)) + 1 \le 2n + 1$, while the black-root implication is vacuous. For a black node $\mathtt{node}\,\mathtt{B}\,l\,x\,r$ at black-height $n + 1$, the second part of the inductive hypothesis gives $h(l), h(r) \le 2n + 1$, so $h(t) \le (2n + 1) + 1 = 2(n + 1) \le 2(n + 1) + 1$.
\end{proof}

\begin{corollary}[Exponential-Size and Explicit Logarithmic Height Bounds]
\label{cor:log-bounds}
\begin{enumerate}
\item (\texttt{pow\_half\_height\_le\_size\_add\_one}, \texttt{rb\_pow\_half\_height\_le\_size\_add\_one}) For any tree satisfying \texttt{NoRedRed t} and \texttt{HasBlackHeight t n} (and in particular any \texttt{IsRBTree t}),
\[
2^{\lfloor h(t)/2 \rfloor} \le \mathrm{size}(t) + 1.
\]
\item (\texttt{size\_add\_one\_le\_pow\_height}) For any binary tree $t : \mathrm{RBTree}\,\alpha$,
\[
\mathrm{size}(t) + 1 \le 2^{h(t)}.
\]
\item (\texttt{rb\_height\_le\_two\_log2}, \texttt{log2\_size\_add\_one\_le\_height}, \texttt{height\_le\_two\_log2\_add\_one}) For every \texttt{IsRBTree t},
\[
\lfloor \log_2(\mathrm{size}(t) + 1) \rfloor \le h(t) \le 2 \lfloor \log_2(\mathrm{size}(t) + 1) \rfloor,
\]
and without the black-root assumption, $h(t) \le 2\lfloor \log_2(\mathrm{size}(t) + 1) \rfloor + 1$.
\end{enumerate}
\end{corollary}
\begin{proof}
For (1), Theorem~\ref{thm:height-bh}(2) gives $h(t) \le 2n + 1$, so $\lfloor h(t)/2 \rfloor \le n$ in integer division; monotonicity of $k \mapsto 2^k$ and the size lower bound yield $2^{\lfloor h(t)/2 \rfloor} \le 2^n \le \mathrm{size}(t) + 1$. Part~(2) follows by structural induction on $t$: at $\mathtt{node}\_\,l\,x\,r$, $\mathrm{size}(t) + 1 = (\mathrm{size}(l) + 1) + (\mathrm{size}(r) + 1) \le 2^{h(l)} + 2^{h(r)} \le 2 \cdot 2^{\max(h(l), h(r))} = 2^{h(t)}$. Part~(3) follows immediately from Lean core's \texttt{Nat.log2} characterizations (\texttt{Nat.le\_log2}, \texttt{Nat.log2\_lt}, and \texttt{Nat.log2\_two\_pow}).
\end{proof}

\section{Verified Lookup and Comparison-Count Bound}
\label{sec:lookup}

We define recursive binary search lookup \texttt{contains k t : Bool} together with its comparison counter \texttt{containsSteps k t : Nat} (counting $0$ at \texttt{empty}, $1$ on a match, and $1$ plus the recursive count on descent).

\begin{theorem}[Lookup Correctness and Logarithmic Complexity]
\begin{enumerate}
\item (\texttt{contains\_iff\_mem}) For every $k : \alpha$ and BST $t$, $\mathrm{contains}\,k\,t = \mathtt{true} \leftrightarrow \mathrm{mem}\,k\,t$.
\item (\texttt{containsSteps\_le\_height}) For every $k : \alpha$ and tree $t$, $\mathrm{containsSteps}\,k\,t \le h(t)$.
\item (\texttt{rb\_containsSteps\_le\_two\_log2}) For every $k : \alpha$ and \texttt{IsRBTree t},
\[
\mathrm{containsSteps}\,k\,t \le 2 \lfloor \log_2(\mathrm{size}(t) + 1) \rfloor.
\]
\end{enumerate}
\end{theorem}

The proof of \texttt{contains\_iff\_mem} proceeds by structural induction using \texttt{RBOrd.lt\_irrefl}, \texttt{RBOrd.lt\_asymm}, and \texttt{RBOrd.lt\_trichotomous}, and notably depends only on \texttt{propext}.

\section{Okasaki's 4-Case \texttt{balance} Function}
\label{sec:balance}

Following Okasaki \cite{okasaki1999}, all four red-red configurations beneath a black node map to the exact same balanced tree with a red root and two black children:
\begin{align*}
\mathtt{balance}\;\mathtt{B}\;(\mathtt{R}(\mathtt{R}\,a\,x\,b)\,y\,c)\;z\;d &= \mathtt{R}(\mathtt{B}\,a\,x\,b)\,y\,(\mathtt{B}\,c\,z\,d), \\
\mathtt{balance}\;\mathtt{B}\;(\mathtt{R}\,a\,x\,(\mathtt{R}\,b\,y\,c))\;z\;d &= \mathtt{R}(\mathtt{B}\,a\,x\,b)\,y\,(\mathtt{B}\,c\,z\,d), \\
\mathtt{balance}\;\mathtt{B}\;a\;x\;(\mathtt{R}(\mathtt{R}\,b\,y\,c)\,z\,d) &= \mathtt{R}(\mathtt{B}\,a\,x\,b)\,y\,(\mathtt{B}\,c\,z\,d), \\
\mathtt{balance}\;\mathtt{B}\;a\;x\;(\mathtt{R}\,b\,y\,(\mathtt{R}\,c\,z\,d)) &= \mathtt{R}(\mathtt{B}\,a\,x\,b)\,y\,(\mathtt{B}\,c\,z\,d), \\
\mathtt{balance}\;c\;a\;x\;b &= \mathtt{node}\;c\;a\;x\;b \quad\text{(otherwise)}.
\end{align*}
On a red root, \texttt{balance} is definitionally the identity constructor (\texttt{balance\_red}). For black roots, we define the helper predicate \texttt{NoRootRedRed t} (stating that if $t$ is red-rooted, both its children satisfy \texttt{isBlackRoot}) and establish a single 5-way structural characterization (\texttt{balance\_black\_cases}): either one of the four explicit red-red patterns fires, or both children satisfy \texttt{NoRootRedRed} and \texttt{balance B l x r = node B l x r}. From this characterization we prove the full suite of preservation lemmas:

\begin{theorem}[Correctness of Okasaki's \texttt{balance}]
For all $c : \mathrm{Color}$, $l, r : \mathrm{RBTree}\,\alpha$, $x, k : \alpha$, and $n : \mathbb{N}$:
\begin{enumerate}
\item (\texttt{balance\_mem}) $\mathrm{mem}(k, \mathrm{balance}\,c\,l\,x\,r) \leftrightarrow \mathrm{mem}(k, l) \lor k = x \lor \mathrm{mem}(k, r)$.
\item (\texttt{balance\_size}) $\mathrm{size}(\mathrm{balance}\,c\,l\,x\,r) = \mathrm{size}(l) + 1 + \mathrm{size}(r)$.
\item (\texttt{balance\_hasBlackHeight}) $\mathrm{HasBlackHeight}\,(\mathtt{node}\,c\,l\,x\,r)\,n \implies \mathrm{HasBlackHeight}\,(\mathrm{balance}\,c\,l\,x\,r)\,n$.
\item (\texttt{balance\_isBST}) $\mathrm{IsBST}\,(\mathtt{node}\,c\,l\,x\,r) \implies \mathrm{IsBST}\,(\mathrm{balance}\,c\,l\,x\,r)$.
\item (\texttt{balance\_noRedRed\_left}) $\mathrm{AlmostNoRedRed}\,l \land \mathrm{NoRedRed}\,r \implies \mathrm{NoRedRed}\,(\mathrm{balance}\,\mathtt{B}\,l\,x\,r)$.
\item (\texttt{balance\_noRedRed\_right}) $\mathrm{NoRedRed}\,l \land \mathrm{AlmostNoRedRed}\,r \implies \mathrm{NoRedRed}\,(\mathrm{balance}\,\mathtt{B}\,l\,x\,r)$.
\end{enumerate}
\end{theorem}

In (5) and (6), the two opposite-side red-red cases contradict \texttt{NoRedRed} on the intact child, the two same-side cases emit a red root whose two children are explicitly black (with all four grandchildren inheriting \texttt{NoRedRed}), and in the default case \texttt{NoRootRedRed} upgrades \texttt{AlmostNoRedRed} to full \texttt{NoRedRed} (\texttt{noRedRed\_of\_almost\_and\_noRootRedRed}).

\section{Verified Insertion (\texttt{ins} and \texttt{insert})}
\label{sec:insert}

Recursive insertion \texttt{ins x t} inserts a red leaf at \texttt{empty}, descends left if $x < y$ applying \texttt{balance c (ins x l) y r}, descends right if $y < x$ applying \texttt{balance c l y (ins x r)}, and returns the node unchanged when $x = y$. Top-level insertion is $\mathrm{insert}\,x\,t = \mathrm{makeBlack}\,(\mathrm{ins}\,x\,t)$.

\begin{theorem}[Core Invariant Theorem for \texttt{ins}, \texttt{ins\_rb\_inv}]
Let $x : \alpha$, $t : \mathrm{RBTree}\,\alpha$, and $n : \mathbb{N}$ satisfy \texttt{NoRedRed t} and \texttt{HasBlackHeight t n}. Then:
\begin{enumerate}
\item $\mathrm{HasBlackHeight}\,(\mathrm{ins}\,x\,t)\,n$,
\item $\mathrm{isBlackRoot}\,t \implies \mathrm{NoRedRed}\,(\mathrm{ins}\,x\,t)$, and
\item $\mathrm{AlmostNoRedRed}\,(\mathrm{ins}\,x\,t)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Induct on \texttt{HasBlackHeight t n}. At \texttt{empty}, $\mathrm{ins}\,x\,\mathtt{empty} = \mathtt{node}\,\mathtt{R}\,\mathtt{empty}\,x\,\mathtt{empty}$ has black-height~$0$ and satisfies \texttt{NoRedRed} (hence \texttt{AlmostNoRedRed}). At a red node $\mathtt{node}\,\mathtt{R}\,l\,y\,r$, both children are black-rooted; when descending into $l$ (or symmetrically $r$), part~(2) of the inductive hypothesis yields full \texttt{NoRedRed (ins x l)}, and since $\mathrm{balance}\,\mathtt{R}$ is the identity, the result has exact black-height~$n$ and satisfies \texttt{AlmostNoRedRed} (while \texttt{isBlackRoot t} is vacuous). At a black node $\mathtt{node}\,\mathtt{B}\,l\,y\,r$ of black-height $n + 1$, part~(3) of the inductive hypothesis gives \texttt{AlmostNoRedRed} on the modified child, so \texttt{balance\_noRedRed\_left} (or \texttt{right}) restores full \texttt{NoRedRed} and \texttt{balance\_hasBlackHeight} preserves exact black-height $n + 1$.
\end{proof}

Combining \texttt{ins\_rb\_inv} with the \texttt{makeBlack} lemmas, \texttt{mem\_ins}, \texttt{ins\_isBST}, and exact size induction yields the complete specification of \texttt{insert}:

\begin{theorem}[Complete Specification of \texttt{insert}]
For all $k, x : \alpha$ and $t : \mathrm{RBTree}\,\alpha$:
\begin{enumerate}
\item (\texttt{mem\_insert}) $\mathrm{mem}(k, \mathrm{insert}\,x\,t) \leftrightarrow k = x \lor \mathrm{mem}(k, t)$.
\item (\texttt{insert\_isBST}, \texttt{contains\_insert}) If \texttt{IsBST t}, then \texttt{IsBST (insert x t)} and $\mathrm{contains}\,k\,(\mathrm{insert}\,x\,t) = \mathtt{true} \leftrightarrow k = x \lor \mathrm{mem}(k, t)$.
\item (\texttt{insert\_hasBlackHeight}, \texttt{insert\_blackHeight\_cases}) If \texttt{IsRBTree t}, then either $\mathrm{bh}(\mathrm{insert}\,x\,t) = \mathrm{bh}(t)$ or $\mathrm{bh}(\mathrm{insert}\,x\,t) = \mathrm{bh}(t) + 1$ (with the corresponding \texttt{HasBlackHeight} witness).
\item (\texttt{insert\_isRBTree}, \texttt{insert\_isOrderedRBTree}) \texttt{insert} preserves both \texttt{IsRBTree} and \texttt{IsOrderedRBTree}.
\item (\texttt{insert\_size\_of\_mem}, \texttt{insert\_size\_of\_not\_mem}, \texttt{insert\_size\_le}) On any BST $t$, $\mathrm{size}(\mathrm{insert}\,x\,t) = \mathrm{size}(t)$ if $\mathrm{mem}(x, t)$ and $\mathrm{size}(t) + 1$ if $\neg\,\mathrm{mem}(x, t)$; in particular $\mathrm{size}(\mathrm{insert}\,x\,t) \le \mathrm{size}(t) + 1$.
\end{enumerate}
\end{theorem}

\section{List Construction, Sorting, and Sharpness Witnesses}
\label{sec:fromlist}

Define $\mathrm{fromList}\,xs = xs.\mathrm{foldl}\,(\lambda t\,x \mapsto \mathrm{insert}\,x\,t)\,\mathtt{empty}$, in-order traversal $\mathrm{toList} : \mathrm{RBTree}\,\alpha \to \mathrm{List}\,\alpha$, the strict-sortedness predicate \texttt{StrictSorted}, and $\mathrm{rbSort}\,xs = \mathrm{toList}\,(\mathrm{fromList}\,xs)$.

\begin{theorem}[Verified \texttt{fromList} and \texttt{rbSort}]
For every list $xs : \mathrm{List}\,\alpha$ and key $k : \alpha$:
\begin{enumerate}
\item (\texttt{fromList\_isOrderedRBTree}, \texttt{fromList\_isRBTree}, \texttt{fromList\_isBST}) \texttt{fromList xs} satisfies \texttt{IsOrderedRBTree}.
\item (\texttt{mem\_fromList}, \texttt{contains\_fromList}) $\mathrm{mem}(k, \mathrm{fromList}\,xs) \leftrightarrow k \in xs$ and $\mathrm{contains}\,k\,(\mathrm{fromList}\,xs) = \mathtt{true} \leftrightarrow k \in xs$.
\item (\texttt{fromList\_size\_le}) $\mathrm{size}(\mathrm{fromList}\,xs) \le |xs|$.
\item (\texttt{fromList\_height\_bound}, \texttt{fromList\_height\_le\_two\_log2\_length})
\[
2^{\lfloor h(\mathrm{fromList}\,xs)/2 \rfloor} \le \mathrm{size}(\mathrm{fromList}\,xs) + 1
\quad\text{and}\quad
h(\mathrm{fromList}\,xs) \le 2 \lfloor \log_2(|xs| + 1) \rfloor.
\]
\item (\texttt{mem\_toList}, \texttt{toList\_length}, \texttt{toList\_strictSorted}) For every tree $t$, $k \in \mathrm{toList}\,t \leftrightarrow \mathrm{mem}(k, t)$, $|\mathrm{toList}\,t| = \mathrm{size}(t)$, and \texttt{IsBST t} implies \texttt{StrictSorted (toList t)}.
\item (\texttt{rbSort\_strictSorted}, \texttt{rbSort\_nodup}, \texttt{mem\_rbSort}) \texttt{rbSort xs} is strictly sorted, duplicate-free (\texttt{List.Nodup}), and contains the exact same elements as $xs$.
\end{enumerate}
\end{theorem}

Finally, to certify non-vacuity and sharpness of the bounds over \texttt{Nat}, we exhibit three concrete witnesses:
\begin{itemize}
\item \texttt{sampleTree = fromList [5, 2, 8, 1, 3, 7, 9, 4, 6]} satisfies \texttt{IsOrderedRBTree} (\texttt{sampleTree\_valid}), $\mathrm{size} = 9$ (\texttt{sampleTree\_size}), and $h \le 2\,\mathrm{bh}$ (\texttt{sampleTree\_height\_bound}).
\item \texttt{sharpHeightTree} (black root $4$ with left red child $2$, black grandchildren $1, 3$, red great-grandchild $0$ under $1$, and right black child $5$) satisfies \texttt{IsOrderedRBTree} (\texttt{sharpHeightTree\_valid}) with $\mathrm{bh} = 2$ and exact tightness $h = 4 = 2\,\mathrm{bh}$ (\texttt{sharpHeightTree\_tight}).
\item \texttt{sharpSizeTree} (complete black tree of keys $1, 2, 3$) satisfies \texttt{IsOrderedRBTree} (\texttt{sharpSizeTree\_valid}) with $\mathrm{bh} = 2$ and exact tightness $\mathrm{size} = 3 = 2^{\mathrm{bh}} - 1$ (\texttt{sharpSizeTree\_tight}).
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{RedBlackTrees.lean} (1{,}320 lines, 51{,}449 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} records all 30 \texttt{\#print axioms} declarations from \texttt{anc/verification.log}: 25 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 2 depend on \texttt{[propext, Classical.choice]}, and 3 depend only on \texttt{[propext]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Black-height agreement & \texttt{HasBlackHeight.eq\_blackHeight} & \texttt{propext} \\
Black-height uniqueness & \texttt{HasBlackHeight.unique} & \texttt{propext} \\
Exponential size lower bound & \texttt{size\_add\_one\_ge\_pow\_of\_hasBlackHeight} & \texttt{propext, Classical.choice, Quot.sound} \\
RB size lower bound & \texttt{rb\_size\_ge\_pow\_blackHeight} & \texttt{propext, Classical.choice, Quot.sound} \\
Black-height $\le$ height & \texttt{rb\_blackHeight\_le\_height} & \texttt{propext, Classical.choice, Quot.sound} \\
Height $\le 2\,\mathrm{bh}$ (black root) & \texttt{height\_le\_two\_bh\_of\_blackRoot} & \texttt{propext, Classical.choice, Quot.sound} \\
Height $\le 2\,\mathrm{bh} + 1$ (general) & \texttt{height\_le\_two\_bh\_add\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
RB height $\le 2\,\mathrm{bh} + 1$ & \texttt{rb\_height\_le\_two\_bh\_add\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
$2^{\lfloor h/2 \rfloor} \le \mathrm{size} + 1$ & \texttt{pow\_half\_height\_le\_size\_add\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
RB $2^{\lfloor h/2 \rfloor} \le \mathrm{size} + 1$ & \texttt{rb\_pow\_half\_height\_le\_size\_add\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Binary tree size $\le 2^h - 1$ & \texttt{size\_add\_one\_le\_pow\_height} & \texttt{propext, Classical.choice, Quot.sound} \\
RB height $\le 2\log_2(\mathrm{size}+1)$ & \texttt{rb\_height\_le\_two\_log2} & \texttt{propext, Classical.choice, Quot.sound} \\
$\log_2(\mathrm{size}+1) \le$ height & \texttt{log2\_size\_add\_one\_le\_height} & \texttt{propext, Classical.choice, Quot.sound} \\
Lookup correctness & \texttt{contains\_iff\_mem} & \texttt{propext} \\
Lookup $O(\log n)$ steps & \texttt{rb\_containsSteps\_le\_two\_log2} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{balance} membership & \texttt{balance\_mem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{balance} size preservation & \texttt{balance\_size} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{balance} black-height & \texttt{balance\_hasBlackHeight} & \texttt{propext, Classical.choice} \\
\texttt{balance} BST preservation & \texttt{balance\_isBST} & \texttt{propext, Classical.choice} \\
\texttt{balance} color fix (left) & \texttt{balance\_noRedRed\_left} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{balance} color fix (right) & \texttt{balance\_noRedRed\_right} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{insert} membership & \texttt{mem\_insert} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{insert} BST preservation & \texttt{insert\_isBST} & \texttt{propext, Classical.choice, Quot.sound} \\
Core \texttt{ins} invariant & \texttt{ins\_rb\_inv} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{insert} black-height change & \texttt{insert\_blackHeight\_cases} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{insert} full invariant & \texttt{insert\_isOrderedRBTree} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fromList} full invariant & \texttt{fromList\_isOrderedRBTree} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fromList} membership & \texttt{mem\_fromList} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{fromList} $\log_2$ height bound & \texttt{fromList\_height\_le\_two\_log2\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{rbSort} strict sortedness & \texttt{rbSort\_strictSorted} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{RedBlackTrees.lean} (namespace \texttt{RedBlackTrees}; verbatim transcript in \texttt{anc/verification.log}). Totals: 25 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 2 using \texttt{[propext, Classical.choice]}, 3 using \texttt{[propext]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}